\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Free and wired random-cluster measures with cluster weight below two},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, FK percolation, phase transition, continuity, long-range percolation, transitive graphs, layered media}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\cI}{\mathcal I}

\newcommand{\cN}{\mathcal N}
\newcommand{\1}{\mathbf 1}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\nconn}{\not\leftrightarrow}
\newcommand{\fr}{\phi^0}
\newcommand{\wi}{\phi^1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\title{\bfseries Free and wired random-cluster measures\\ with cluster weight below two}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25617203}}
\begin{document}
\maketitle
\begin{abstract}
We consider the random-cluster model with cluster weight \(1\le q<2\) and summable couplings on an arbitrary infinite graph. The probability that a vertex is in an infinite cluster under the free measure is at least a constant, which depends only on \(q\), times the probability under the wired measure. So both measures have the same critical point, and if the free measure has no infinite cluster there, then the wired measure has none and the two measures agree. The comparison fails at \(q=2\). It follows from an inequality in a recent preprint of Wu and Yang, who used it to prove that the critical wired measure on \(\Z^d\), \(d\ge3\), with nearest-neighbour couplings has no infinite cluster if \(1<q<2\). We extend their theorem to unimodular transitive graphs of at least cubic growth, with couplings of any range. For long-range models on \(\Z^d\) with couplings of order \(|x|^{-s}\), \(d<s<2d\), we answer for \(1<q<2\) a question of Berger: in every dimension the critical wired measure has no infinite cluster. We also treat models that are invariant only under translations in three or more directions, such as layered media, half-spaces and sublattices of defects. For layered media we need a condition on the layers, and an example with unbounded couplings shows that some condition is necessary. The method is that of Wu and Yang.
\end{abstract}

\section{Introduction}

\subsection{The model}

Let \(V\) be a countable infinite set. For every pair \(e=xy\) of different elements of \(V\) let \(J_e=J_{xy}\ge0\) be given, with \(\sum_yJ_{xy}<\infty\) for every \(x\). The pairs with \(J_e>0\) are called edges, and we assume that they connect \(V\). There can be infinitely many edges at a vertex. The random-cluster model with cluster weight \(q\ge1\) on a finite graph with edge weights \(w_e\ge0\) is the probability measure on sets \(\omega\) of edges, called open, with weights
\begin{equation}\label{eq:rc}
 q^{k(\omega)}\prod_{e\in\omega}w_e ,
\end{equation}
where \(k(\omega)\) is the number of clusters, that is, of connected components, isolated vertices included. Here \(w_e=e^{\beta J_e}-1\) with \(\beta>0\), so that \(p_e=w_e/(1+w_e)=1-e^{-\beta J_e}\) is the usual edge parameter. For finite \(\Lambda\subset V\) let \(\fr_\Lambda\) be the measure for the edges inside \(\Lambda\). Let \(\wi_\Lambda\) be the measure in which all vertices outside \(\Lambda\) are identified to one vertex \(g\). In it, \(y\in\Lambda\) is joined to \(g\) by an edge of weight \(\exp(\beta\sum_{z\notin\Lambda}J_{yz})-1\). As \(\Lambda\) increases to \(V\), these measures converge to the \emph{free} measure \(\fr=\fr_{\beta J}\) and the \emph{wired} measure \(\wi=\wi_{\beta J}\) \cite{Gri,Hut1}. Let \(C_x\) be the cluster of \(x\), and
\[
 \theta^i_x(\beta)=\phi^i_{\beta J}(|C_x|=\infty),\qquad i\in\{0,1\}.
\]
Whether \(\theta^i_x(\beta)>0\) does not depend on \(x\). We write \(\theta^i=0\) if this is not the case. Let \(\beta_c\) be the infimum of all \(\beta\) with \(\theta^1(\beta)>0\). For \(q=1\) both measures are independent percolation, for \(q=2\) the model is connected to the Ising model, and for integers \(q\ge3\) to the Potts model. There is no such spin model for \(1<q<2\).

\subsection{Comparison of the free and the wired measure}

\begin{theorem}\label{th:comp}
Let \(1\le q<2\). Then for all \(V\), \(J\) as above, all \(\beta>0\) and all \(x\in V\)
\[
 \theta^0_x(\beta)\ \ge\ c_q\,\theta^1_x(\beta),\qquad c_q=\Bigl(\frac{2-q}{500}\Bigr)^2 .
\]
\end{theorem}

\begin{corollary}\label{co:comp}
Let \(1\le q<2\). The infimum of all \(\beta\) with \(\theta^0(\beta)>0\) is also \(\beta_c\). If \(\theta^0(\beta)=0\), then \(\theta^1(\beta)=0\) and \(\fr_{\beta J}=\wi_{\beta J}\).
\end{corollary}

There is no assumption on the graph. For \(\Z^d\), \(d\ge2\), with nearest-neighbour couplings Theorem~\ref{th:comp} is due to Wu and Yang \cite{WY2}. It follows from their inequality for finite graphs, which we state in Section~\ref{se:input}, and the proof for general graphs is the same up to the treatment of the boundary. We state it separately because of its consequences. It does not say that \(\fr=\wi\) for all \(\beta\), and on regular trees this is false if \(1<q<2\), by part (i) of the following proposition. The theorem does not extend to \(q=2\).

\begin{proposition}\label{pr:sharp}
(i) On the tree in which every vertex has \(b+1\ge3\) neighbours, with constant couplings and \(1\le q<2\), the quotient \(\theta^0_x(\beta)/\theta^1_x(\beta)\) converges to \(2-q\) as \(\beta\) decreases to \(\beta_c\). So \(c_q\) cannot be replaced by a constant larger than \(2-q\).

(ii) For \(q=2\) there are a tree with bounded degrees, bounded couplings and a \(\beta\) with \(\theta^1(\beta)>0=\theta^0(\beta)\).
\end{proposition}

Part (ii) follows from a theorem of Pemantle and Peres \cite{PP} on the Ising model on trees. We also show in Proposition~\ref{pr:exp} that the exponent in the inequality of Wu and Yang cannot be larger than \((2-q)/(4-q)\).

\subsection{Transitive graphs}\label{ss:trans}

The question whether there is an infinite cluster at the critical point was studied mostly for \(q=1\) and \(q=2\). For \(q=1\) it was a well-known open problem on \(\Z^d\), \(3\le d\le10\), until 2026. Kozma and Nitzan \cite{KN} had reduced it to an inequality for finite graphs, and a proof of this inequality in the language Lean, produced by Anthropic's Claude under the direction of Leder \cite{Le}, settled it. Wu and Yang \cite{WY1} gave a different proof, and further references are in \cite{WY2}. For \(q=1\) the problem is also reported solved for all quasi-transitive graphs with a nontrivial critical point \cite{OAI} and for long-range models \cite{De}. For \(q=2\) see \cite{ADS,Hut2}. For \(q>2\) the free and the wired measure can have different critical points, for example on some nonamenable planar graphs if \(q\) is large \cite{HJL}, and the wired measure can have infinite clusters at its critical point, for example on regular trees \cite{Ha}.

An automorphism of \((V,J)\) is a bijection \(\gamma\) of \(V\) with \(J_{\gamma x\,\gamma y}=J_{xy}\). We say that a group \(\Gamma\) of automorphisms is unimodular if \(\sum_yf(x,y)=\sum_yf(y,x)\) for all \(x\) and all functions \(f\ge0\) on \(V\times V\) with \(f(\gamma x,\gamma y)=f(x,y)\) for \(\gamma\in\Gamma\). This is the mass transport principle \cite{BLPS}. It holds for \(\Z^d\) acting on itself, and more generally for every countable group acting on itself.

\begin{theorem}\label{th:trans}
Let \(1\le q<2\), and suppose that \((V,J)\) has a unimodular and transitive group \(\Gamma\) of automorphisms. Suppose that there are \(c_0,c_1>0\) and a \(\Gamma\)-invariant set of edges with \(J_e\ge c_0\) that forms a connected graph on \(V\) in which every ball of radius \(r\ge1\) has at least \(c_1r^3\) vertices, and only finitely many. If \(\beta_c<\infty\), then \(\theta^0(\beta_c)=\theta^1(\beta_c)=0\) and \(\fr_{\beta_cJ}=\wi_{\beta_cJ}\).
\end{theorem}

In particular this holds on \(\Z^d\), \(d\ge3\), for \emph{all} summable translation-invariant couplings whose edges connect \(\Z^d\). For constant couplings on the nearest-neighbour graph \(\Z^d\) this is the theorem of Wu and Yang \cite{WY2}. For \(q=1\) the theorem is contained in results of Demin \cite{De}, and for locally finite graphs with constant couplings in \cite{OAI}; it is new for \(1<q<2\). For locally finite transitive graphs, the ones with a unimodular automorphism group include all Cayley graphs and all amenable transitive graphs \cite{SW}. By the theorems of Gromov and Trofimov \cite{Tr,TT} a transitive graph has either at most quadratic or at least cubic growth. Consider locally finite transitive graphs with constant couplings, \(\beta_c<\infty\) and \(1<q<2\). If the automorphism group is not unimodular, then the graph is nonamenable \cite{SW}, so it has exponential growth, and this case is discussed below. So what is left open is the case of quadratic growth. There the result is known for the square lattice, by a theorem of Duminil-Copin, Sidoravicius and Tassion \cite{DST} for \(1\le q\le4\).

The theorem includes nonamenable graphs. For quasi-transitive unimodular nonamenable graphs and all \(q\ge1\) H\"aggstr\"om, Jonasson and Lyons \cite[Theorem~3.1]{HJL} proved \(\theta^0=0\) at the critical point of the free measure. For the wired measure they gave conditions that are equivalent to the absence of infinite clusters. By Corollary~\ref{co:comp} these conditions are satisfied for \(1<q<2\), also in the quasi-transitive case. So the critical wired measure has no infinite cluster. For \(q=2\) Hutchcroft \cite{Hut2} proved this for unimodular nonamenable transitive graphs, and for \(q>2\) it is false on trees \cite{Ha}. Similarly, Hutchcroft \cite[Corollary~1.6]{Hut1} states \(\theta^0=0\) at the critical point of the free measure on all locally finite transitive graphs of exponential growth, unimodular or not, and Corollary~\ref{co:comp} gives the same for the wired measure if \(q<2\).

\subsection{Long-range models in all dimensions}

In dimensions \(1\) and \(2\) the growth condition of Theorem~\ref{th:trans} does not hold, but there is a result for heavy tails.

\begin{theorem}\label{th:lr}
Let \(d\ge1\) and \(V=\Z^d\), \(J_{xy}=J(x-y)\), where \(J\) is summable and symmetric and \(\liminf_{|x|\to\infty}|x|^sJ(x)>0\) for some \(d<s<2d\). Then \(0<\beta_c<\infty\). For every real \(q\ge1\) there is no infinite cluster under the free measure at the critical point of the free measure. If \(1\le q<2\), then \(\theta^1(\beta_c)=0\) and \(\fr_{\beta_cJ}=\wi_{\beta_cJ}\).
\end{theorem}

The statement on the free measure is due to Berger \cite[Theorem~5.1]{Be}. In the proof there a lemma for independent percolation is said to carry over without change. One step there, in which a configuration is split into two independent parts, is justified for integers \(q\), but it can fail for \(1<q<2\). We explain this in Section~\ref{se:lr}, where we give a different argument for this step and a complete proof. Berger asked whether the \emph{wired} random-cluster model with \(d<s<2d\) has an infinite cluster at the critical temperature \cite[Question~6.6]{Be}. Theorem~\ref{th:lr} answers this for \(1<q<2\): there is none. Berger also stated the question in a second form, as the question whether the \(q\)-state Potts model has only one Gibbs measure at the critical temperature. This concerns integers \(q\ge2\), and we have no result on it. For three or more states a positive answer cannot be expected in general: Biskup, Chayes and Crawford \cite{BCC} proved that in dimension \(1\) for every \(1<s<2\) there are couplings with this decay for which the three-state Potts model has a first-order transition. For \(q=2\) see \cite{ADS}. In dimensions \(d\ge3\) Theorem~\ref{th:trans} gives more than the last statement of Theorem~\ref{th:lr}, since it has no condition on the decay.

\subsection{Three or more translation directions}

Let \(k\ge3\), \(V=\Z^k\times I\) with a countable set \(I\), whose elements we call heights, and let \(J\) be invariant under the translations of \(\Z^k\). We make no assumption on how \(J\) depends on the heights. This includes slabs, half-spaces, and layered media in which the couplings of each layer are chosen at random and then fixed. For a finite set \(F\subset I\) we call \(\Z^k\times F\) a strip.

\begin{theorem}\label{th:strip}
Let \(1\le q<2\), \(\beta>0\), and let \(J^{(n)}\), \(n\ge1\), be couplings on \(\Z^k\times I\), \(k\ge3\), that are invariant under \(\Z^k\) and increase to the summable couplings \(J\) as \(n\to\infty\). Suppose that \(\wi_{\beta J^{(n)}}\) has no infinite cluster for every \(n\). Then \(\fr_{\beta J}\)-almost surely no cluster has infinitely many vertices in a strip.
\end{theorem}

If \(0<\beta_c<\infty\), then with \(\beta=\beta_c\) and \(J^{(n)}=(1-\frac1{n+1})J\) this is a statement on the critical point. If \(I\) is finite, it says that there is no infinite cluster, and by Corollary~\ref{co:comp} also \(\theta^1(\beta_c)=0\). If \(I\) is infinite, there could be infinite clusters that have only finitely many vertices in every strip. The following two theorems exclude them in two situations. The first concerns layered media. For \(I=\N\) condition (c) says that the horizontal nearest-neighbour couplings are bounded below at arbitrarily large heights, and for \(I=\Z\) the same in both directions.

\begin{theorem}\label{th:layer}
Let \(1\le q<2\), \(k\ge3\), and let \(I\) be the vertex set of an infinite, connected and locally finite graph. Let \(J\) be invariant under \(\Z^k\), with \(0<\beta_c<\infty\), such that
\begin{enumerate}
\item[\textup{(a)}] \(J_e>0\) for all edges \(\{(x,h),(y,h)\}\) with \(|x-y|_1=1\) and for all \(\{(x,h),(x,h')\}\) with \(\{h,h'\}\) an edge of \(I\);
\item[\textup{(b)}] all other pairs \(\{(x,h),(y,h')\}\) with \(J_e>0\) have \(h=h'\);
\item[\textup{(c)}] there are pairwise disjoint sets \(I_1,I_2,\dots\subset I\) of bounded size, such that for every finite \(S\subset I\) and all large \(j\) the set \(I_j\) is disjoint from \(S\) and the components of \(I\setminus I_j\) that meet \(S\) are finite, and \(\inf J_e>0\) over the edges \(\{(x,h),(y,h)\}\) with \(|x-y|_1=1\) and \(h\in I_1\cup I_2\cup\cdots\).
\end{enumerate}
Then \(\theta^0(\beta_c)=\theta^1(\beta_c)=0\) and \(\fr_{\beta_cJ}=\wi_{\beta_cJ}\).
\end{theorem}

The second concerns a change of the couplings in a strip of a model that does not percolate.

\begin{theorem}\label{th:defect}
Let \(1\le q<2\), \(k\ge3\), \(\beta>0\), and let \(F\subset I\) be finite. Let \(J\), \(J'\) and \(J^{(1)}\le J^{(2)}\le\cdots\) be summable couplings that are invariant under \(\Z^k\), with \(J^{(n)}\) increasing to \(J'\), such that \(J^{(n)}\ge J\), and \(J'_e=J_e\) for all \(e\) that are not contained in the strip \(\Z^k\times F\). If \(\fr_{\beta J}\) and all \(\wi_{\beta J^{(n)}}\) have no infinite cluster, then \(\wi_{\beta J'}\) has no infinite cluster.
\end{theorem}

For example, let \(3\le k<d\), and consider \(\Z^d\) with nearest-neighbour couplings that are \(K\) on the sublattice \(\Z^k\times\{0\}\) and \(1\) elsewhere. Let \(\beta\) be smaller than the critical value for \(K=1\), and let \(K_c(\beta)\) be the supremum of all \(K\) for which there is no infinite cluster. It is finite, because the sublattice alone has an infinite cluster if \(K\) is large. Then there is no infinite cluster at \(K=K_c(\beta)\). We found no earlier proof of this, not even for \(q=1\). The phase diagram for \(q=1\) and the uniqueness of the infinite cluster were studied in \cite{NW,IJM,LMSV}. For half-spaces with constant couplings and \(q=1\) the absence of percolation at the critical point is a classical theorem of Barsky, Grimmett and Newman \cite{BGN}.

Some condition in the place of (c) is needed in Theorem~\ref{th:layer}.

\begin{proposition}\label{pr:ex}
Let \(k\ge1\), \(q\ge1\) and \(V=\Z^k\times\{3,4,\dots\}\). Let the coupling of \(\{(x,h),(x,h+1)\}\) be \(\log h+2\log\log h\), and let the coupling of \(\{(x,h),(y,h)\}\), \(|x-y|_1=1\), be \(\varepsilon4^{-h}\). If \(0<\varepsilon<1/k\), then \(\beta_c=1\), and at \(\beta_c\) there are infinite clusters under \(\fr\) and \(\wi\).
\end{proposition}

The couplings in this example are not bounded. We do not know whether (c) is needed for bounded couplings.

\subsection{On the proofs, and what they rest on}

Theorem~\ref{th:comp}, Corollary~\ref{co:comp}, Theorems~\ref{th:trans}, \ref{th:strip}, \ref{th:layer} and~\ref{th:defect} and the last statement of Theorem~\ref{th:lr} rest on the separation inequality of Wu and Yang \cite[Theorem~1.2]{WY2}, which is quoted as \eqref{eq:S} below. Their paper is a preprint of December 2026 and has not been refereed. For this paper one AI reader went through the proofs of the inequality and of the lemmas that we use, and another one looked for counterexamples, also numerically on small graphs. They found no gap and no counterexample. This is no substitute for a refereeing process. Theorem~\ref{th:comp} is a short consequence. The proofs of Theorems~\ref{th:trans} and~\ref{th:strip} follow Section~3 and Section~4 of \cite{WY2}, which build on \cite{AKN,Hut0,WY1}. The changes are as follows. In transitive graphs there is no tiling, and we use a random packing by balls and the mass transport principle. In a strip we count only the vertices of the strip, and the tiles must consist of vertices that are counted. At the end we use the left-continuity of the free measure and Theorem~\ref{th:comp} instead of crossing probabilities of boxes, so that the range of the couplings plays no role. Theorem~\ref{th:layer} also uses a theorem on the uniqueness of the infinite cluster from \cite{Pe}, which is a preprint of the present author.

The method compares scales \(2^j\) in space with cluster sizes \(7^j\), and it needs that a ball of radius \(2^j\) has many more than \(7^j\) vertices. With a different choice of the constants the number \(7\) could be replaced by any number larger than \(4\), but not by \(4\). So the method says nothing on graphs of quadratic growth, or on two translation directions. At \(q=2\) it gives nothing, by Proposition~\ref{pr:sharp}.

\section{Preliminaries}\label{se:input}

\subsection{Standard facts}

We use the following facts for \(q\ge1\) \cite{Gri}. They hold for the weighted graphs considered here, see \cite{Hut1}. The random-cluster measure on a finite graph satisfies the FKG inequality. The probability of an increasing event increases if weights are increased, if edges are added, or if vertices are identified. Given the states of all other edges, an edge \(e\) is open with probability \(p_e\) or \(p_e/(p_e+q(1-p_e))\), according to whether its ends are joined by other open edges or not. So
\begin{equation}\label{eq:energy}
 \frac{p_e}{q}\ \le\ \frac{p_e}{p_e+q(1-p_e)}\ \le\ \Prob(e\text{ open}\mid\text{other edges})\ \le\ p_e ,
\end{equation}
and this also holds under \(\fr\) and \(\wi\). In particular both are dominated by independent percolation with parameters \(p_e\), and by the Borel--Cantelli lemma every vertex has only finitely many open edges almost surely. On increasing events that depend on the edges inside a fixed finite set, \(\fr_\Lambda\) increases and \(\wi_\Lambda\) decreases as \(\Lambda\) increases, and \(\fr\) is dominated by \(\wi\). Both limits are invariant under the automorphisms of \((V,J)\).

We fix finite sets \(\Lambda_1\subset\Lambda_2\subset\cdots\) with union \(V\). For sets \(A,B\) let \(A\conn B\) be the event that an open path joins \(A\) and \(B\). A cluster is infinite if and only if it is contained in no \(\Lambda_R\), so
\begin{equation}\label{eq:inf}
 \phi^i(x\conn V\setminus\Lambda_R)\ \downarrow\ \theta^i_x\qquad(R\to\infty).
\end{equation}
Since \(\fr_{\Lambda_1},\fr_{\Lambda_2},\dots\) is a stochastically increasing sequence with limit \(\fr\), there are, on one probability space, random configurations \(\omega_1\subset\omega_2\subset\cdots\) with laws \(\fr_{\Lambda_1},\fr_{\Lambda_2},\dots\), whose union \(\omega\) has the law \(\fr\). Then
\begin{equation}\label{eq:M}
 C_x(\omega_M)\ \uparrow\ C_x(\omega)\qquad(M\to\infty).
\end{equation}

An event is called a finitely decided increasing event if it is the union over \(R\) of increasing events \(A_R\), where \(A_R\) depends only on the edges inside \(\Lambda_R\). The probability \(\fr_{\beta J}(A)\) of such an event is the supremum over \(R\) of \(\fr_{\Lambda_R,\beta J}(A_R)\), if \(A_1\subset A_2\subset\cdots\), as we can assume. For finite \(\Lambda\) the measure \(\fr_{\Lambda,\beta J}\) is continuous in the couplings. So if \(J^{(n)}\) increases to \(J\), then
\begin{equation}\label{eq:left}
 \fr_{J}(A)=\sup_R\sup_n\fr_{\Lambda_R,J^{(n)}}(A_R)=\sup_n\fr_{J^{(n)}}(A).
\end{equation}

\begin{lemma}\label{le:mix}
Let \(\Gamma\) be a group of automorphisms of \((V,J)\) such that for all finite \(A,B\subset V\) there is a \(\gamma\in\Gamma\) with \(\gamma A\cap B=\emptyset\). Then every \(\Gamma\)-invariant event has probability \(0\) or \(1\) under \(\fr\).
\end{lemma}

\begin{proof}
Let \(A\) be an event that depends on the edges inside a finite set \(S\), let \(B\) be an increasing event that depends on the edges inside a finite set \(S'\), and let \(\varepsilon>0\). Choose a finite \(\Lambda\supset S'\) with \(\fr_\Lambda(B)\ge\fr(B)-\varepsilon\), and \(\gamma\) with \(\gamma\Lambda\cap S=\emptyset\). Given the edges inside \(S\), the law of the edges inside \(\gamma\Lambda\) dominates \(\fr_{\gamma\Lambda}\). So \(\fr(A\cap\gamma B)\ge\fr(A)(\fr(B)-\varepsilon)\), and the same holds for the complement of \(A\). The two left sides add up to \(\fr(B)\). Hence \(|\fr(A\cap\gamma B)-\fr(A)\fr(B)|\le\varepsilon\). Every event that depends on finitely many edges is a linear combination of increasing ones, so for all such \(A\), \(B\) and \(\varepsilon\) there is a \(\gamma\) with this property. If \(D\) is invariant, we approximate \(D\) by such an event \(A\) and use this with \(B=A\). It follows that \(\fr(D)=\fr(D)^2\).
\end{proof}

In the last step \(B=A\) is a linear combination of finitely many increasing events, and one \(\gamma\) can be used for all of them.

\subsection{The inequality of Wu and Yang}

Consider a finite graph with edge weights, let \(P\) be the measure \eqref{eq:rc}, and let every vertex have a weight \(\nu_x\ge0\). Let \(\nu(K)=\sum_{x\in K}\nu_x\), and let \(n>0\). A cluster \(K\) is called large if \(\nu(K)\ge n\). For sets \(A\), \(A'\), \(S\) of vertices let \(D(A,A')\) be the event that there are two different large clusters, one of which meets \(A\) and the other \(A'\). Let \(V_S\) be the event that no large cluster meets \(S\). For \(1\le q<2\) let
\[
 t=\frac{2-q}{500}.
\]
The separation inequality \cite[Theorem~1.2]{WY2} says that
\begin{equation}\label{eq:S}
 P\bigl(D(A,A')\cap V_S\bigr)\ \le\ P\bigl(D(A,A')\bigr)\,P(V_S)^{t^2}.
\end{equation}
It is stated there for \(1<q<2\). For fixed weights both sides are continuous in \(q\), so it also holds for \(q=1\). For \(q=1\) and \(\nu\equiv1\) Wu and Yang proved it with the exponent \(\frac13\) \cite{WY1}. For a set \(T\) of vertices let \(P^T\) be the random-cluster measure on the graph in which all vertices of \(T\) are identified. Wu and Yang \cite[Lemma~2.1]{WY2} deduce that
\begin{equation}\label{eq:FW}
 P(S\nconn T)\ \le\ P^T(S\nconn T)^{t^2},\qquad\text{and hence}\qquad P(S\conn T)\ \ge\ t^2P^T(S\conn T).
\end{equation}
We recall the argument, since it is short. For \(T=\emptyset\) there is nothing to prove. Add two vertices \(a\) and \(a'\) and join both to all vertices of \(T\) by edges of weight \(w\). Let \(\nu\) be \(1\) at \(a\) and \(a'\) and \(0\) elsewhere, and \(n=1\). By \eqref{eq:S} with \(A=\{a\}\), \(A'=\{a'\}\), the probability of \(V_S=\{S\nconn\{a,a'\}\}\), given that \(a\) and \(a'\) are not joined, is at most \(P_w(V_S)^{t^2}\). Let \(w\to\infty\). Without conditioning all new edges are open in the limit, and \(P_w(V_S)\to P^T(S\nconn T)\). Given that \(a\) and \(a'\) are not joined, each vertex of \(T\) has at most one open new edge, and in the limit it has exactly one. All vertices of \(T\) in one cluster of the old graph are joined to the same new vertex. So if \(k\) is the number of old clusters and \(N_T\) the number of those that meet \(T\), then there are \(2^{N_T}\) possibilities, and the number of clusters is \(k-N_T+2\). The conditional probability of \(V_S\) converges to
\[
 \frac{E[\1\{S\nconn T\}(2/q)^{N_T}]}{E[(2/q)^{N_T}]}\ \ge\ P(S\nconn T).
\]
The inequality is the FKG inequality: \(\1\{S\nconn T\}\) and \(N_T\) are decreasing, and \(2/q\ge1\). This gives the first part of \eqref{eq:FW}, and the second follows since \(1-(1-u)^{t^2}\ge t^2u\) for \(0\le u\le1\).

\section{Comparison of the free and the wired measure}

\begin{proof}[Proof of Theorem~\ref{th:comp}]
Let \(x\in\Lambda_R\) and \(R<M\). We apply \eqref{eq:FW} to the graph \(\Lambda_M\) with \(S=\{x\}\) and \(T=\Lambda_M\setminus\Lambda_R\). Since \(\fr\) dominates \(\fr_{\Lambda_M}\),
\[
 \fr(x\conn V\setminus\Lambda_R)\ \ge\ \fr_{\Lambda_M}(x\conn T)\ \ge\ t^2\,\bigl(\fr_{\Lambda_M}\bigr)^T(x\conn T).
\]
After the identification of \(T\) the edges inside \(T\) are loops and have no influence on the other edges. What remains is the random-cluster measure on \(\Lambda_R\) and one more vertex \(g\), which is joined to \(y\in\Lambda_R\) by an edge of weight \(\exp(\beta\sum_{z\in T}J_{yz})-1\). As \(M\to\infty\), these finitely many weights converge to those of \(\wi_{\Lambda_R}\). So \(\fr(x\conn V\setminus\Lambda_R)\ge t^2\wi_{\Lambda_R}(x\conn g)\).

We show that \(\wi_{\Lambda_R}(x\conn g)\ge\wi(x\conn V\setminus\Lambda_R)\). If in \(\wi_{\Lambda_{M'}}\) with \(M'>R\) we identify \(\Lambda_{M'}\setminus\Lambda_R\) with \(g\), then we get \(\wi_{\Lambda_R}\). So for \(R<M\le M'\) the probability under \(\wi_{\Lambda_{M'}}\) that \(x\) is joined to \(\Lambda_M\setminus\Lambda_R\) by open edges inside \(\Lambda_M\) is at most \(\wi_{\Lambda_R}(x\conn g)\). We let first \(M'\) and then \(M\) tend to infinity.

Together we have \(\fr(x\conn V\setminus\Lambda_R)\ge t^2\,\wi(x\conn V\setminus\Lambda_R)\). Now let \(R\to\infty\) and use \eqref{eq:inf}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:comp}]
Since \(\theta^0\le\theta^1\), only the equality of the measures has to be proved. Let \(\theta^1(\beta)=0\). Let \(A\) be an increasing event that depends on the edges inside a finite set \(S\subset\Lambda_R\), and let \(R<K<M\). Under \(\wi_{\Lambda_M}\) let \(C_g\) be the cluster of \(g\). Given \(C_g\), the edges inside \(W=\Lambda_M\setminus C_g\) have the law \(\fr_W\), which is dominated by \(\fr\). So
\[
 \wi_{\Lambda_M}(A)\ \le\ \fr(A)+\wi_{\Lambda_M}(S\conn g).
\]
A path from \(S\) to \(g\) has a first edge that leaves \(\Lambda_R\). Either this edge ends at \(g\) or outside \(\Lambda_K\), or \(S\) is joined to \(\Lambda_K\setminus\Lambda_R\) by open edges inside \(\Lambda_K\). By \eqref{eq:energy} the first possibility has probability at most \(\varepsilon(R,K)=\beta\sum_{y\in\Lambda_R}\sum_{z\notin\Lambda_K}J_{yz}\). For the second we let \(M\to\infty\) and get at most \(\wi(S\conn V\setminus\Lambda_R)\). So \(\wi(A)\le\fr(A)+\varepsilon(R,K)+\wi(S\conn V\setminus\Lambda_R)\). We let first \(K\) and then \(R\) tend to infinity. By \eqref{eq:inf} the last term tends to \(0\). So \(\wi(A)\le\fr(A)\).
\end{proof}

The weak limits of finite-volume measures with arbitrary boundary conditions are between \(\fr\) and \(\wi\) in the sense of stochastic domination \cite{Gri}. So if \(\fr=\wi\), then there is only one random-cluster measure.

\begin{proof}[Proof of Proposition~\ref{pr:sharp}]
(i) It is enough to consider the tree in which the root \(x\) has \(b\ge2\) children, as every other vertex. Indeed, the root of the regular tree has \(b+1\) instead of \(b\) branches, and in the limit considered below both \(\theta^0_x\) and \(\theta^1_x\) are changed by the factor \((b+1)/b+o(1)\). Let \(w\) be the weight of the edges.

Consider first the tree of depth \(N\) with its leaves identified, and let \(o_N\) be the probability that the root is joined to the leaves, divided by the probability that it is not. Let \(u\) be a child of the root. We compare the total weight of all configurations in the branch of \(u\) for which the root is joined to the leaves through \(u\) with the total weight of the others. If \(o\) is the corresponding quotient for \(u\) in its own subtree, then this quotient is
\[
 r=\frac{wo}{o+1+w/q},
\]
since an open edge from the root to \(u\) reduces the number of clusters by one if \(u\) is not joined to the leaves. The root is not joined to the leaves if this holds for all \(b\) branches, and then it adds a factor \(q\). So
\begin{equation}\label{eq:rec}
 o_{N+1}=f_w(o_N),\qquad f_w(o)=\frac{(1+r)^b-1}{q}.
\end{equation}
Under the free measure the edges of a tree are independent and open with probability \(\pi=w/(w+q)\). Let \(\pi=(1+\delta)/b\). We have \(r=b\,\pi\frac qb\,o\,(1-(1-\pi)o+O(o^2))\), since \(w/(1+w/q)=q\pi\) and \(1/(1+w/q)=1-\pi\). So, as \(\delta\to0\) and \(o\to0\),
\begin{equation}\label{eq:exp}
 f_w(o)=(1+\delta)o-(1-\tfrac1b)(1-\tfrac q2)\,o^2\,(1+O(\delta))+O(o^3).
\end{equation}

Let \(\delta=0\), so that \(w=q/(b-1)\) and \(1+w/q=b/(b-1)\). We claim that \(f_w(o)<o\) for all \(o>0\). Let \(G(o)=b\log(1+r)-\log(1+qo)\). Then \(G(0)=0\), and with \(r=qo/((b-1)o+b)\) one finds
\[
 G'(o)=\frac{qb^2}{\bigl((b-1)o+b\bigr)\bigl((b-1+q)o+b\bigr)}-\frac q{1+qo}\ <\ 0\qquad(o>0),
\]
because \(\bigl((b-1)o+b\bigr)\bigl((b-1+q)o+b\bigr)>b^2+b(2b-2+q)o\ge b^2+b^2qo\), where the last inequality is \(2(b-1)\ge(b-1)q\). So \(G<0\) and the claim holds. The sequence \(o_N\) is decreasing, and its limit is a fixed point of \(f_w\). So the limit is \(0\), and \(\theta^1=0\) for \(\delta=0\). Since \(\theta^1\) is an infimum of continuous functions of the weights, it tends to \(0\) as \(\delta\downarrow0\).

Let \(\delta>0\). Then \(\theta^0>0\), because the free measure is a supercritical branching process, and so \(\theta^1>0\). Let \(o=\lim_No_N=\theta^1/(1-\theta^1)\), which is a positive fixed point of \(f_w\) and tends to \(0\) as \(\delta\downarrow0\). By \eqref{eq:exp} \(\theta^1\sim o\sim\delta/((1-\frac1b)(1-\frac q2))\). Also \(\theta^0\) is the positive solution of \(\theta=1-(1-\pi\theta)^b\), so \(\theta^0\sim2\delta/(1-\frac1b)\). The quotient tends to \(2(1-\frac q2)=2-q\).

(ii) Consider the tree in which every vertex has two children, let \(\frac12<a<1\), and let the couplings of the edges between the levels \(n-1\) and \(n\) be such that with \(\beta=1\) their weight \(w_n\) satisfies \(w_n/(w_n+2)=\frac12(1+\frac an)\). Under the free measure these are the probabilities of independent open edges. Let \(s_n\) be the probability that a given vertex of level \(n\) is joined to infinity through its descendants. If it is positive, then \(s_n=m_{n+1}s_{n+1}-\frac14(m_{n+1}s_{n+1})^2\) with \(m_n=1+\frac an\), and hence \(1/s_n\ge1/(m_{n+1}s_{n+1})+\frac14\). By iteration \(1/s_0\ge\frac14\sum_{n\ge1}\prod_{i\le n}(1+\frac ai)^{-1}\), where the product is of order \(n^{-a}\), so the sum is infinite. This is a contradiction, and \(\theta^0=0\).

For the wired measure we use the Ising model with couplings \(K_n\) given by \(w_n=e^{2K_n}-1\). Then \(\tanh K_n=w_n/(w_n+2)=\frac12(1+\frac an)\). Pemantle and Peres \cite[Corollary~2.3]{PP} proved for spherically symmetric trees with couplings bounded away from \(0\) and \(\infty\) that there are several Gibbs states if and only if \(\sum_n\prod_{i\le n}(d_i\tanh K_i)^{-2}<\infty\), where \(d_i\) is the number of children of a vertex of level \(i-1\). Here \(d_i\tanh K_i=1+\frac ai\), and the terms are of order \(n^{-2a}\) with \(2a>1\). So there are several Gibbs states, and the magnetization in the plus state at the root is positive. By the coupling of Edwards and Sokal \cite{ES} it is the limit of \(\wi_{\Lambda}(x\conn g)\), which is \(\theta^1_x\).
\end{proof}

The last equality holds in general: \(\wi_{\Lambda_M}(x\conn g)\to\theta^1_x\), by the argument with the first edge that leaves \(\Lambda_R\) in the proof of Corollary~\ref{co:comp}.

If \eqref{eq:S} holds with another exponent \(\epsilon\le1\) for all finite graphs, then Theorem~\ref{th:comp} holds with \(c_q=\epsilon\), and \(\epsilon\le2-q\) by Proposition~\ref{pr:sharp}(i). With the graph from the proof of \eqref{eq:FW} we get a better bound.

\begin{proposition}\label{pr:exp}
Let \(1\le q\le2\). If \(\epsilon>\frac{2-q}{4-q}\), then \eqref{eq:S} is false for some finite graph with \(\epsilon\) in the place of \(t^2\).
\end{proposition}

For \(q=1\) the bound is \(\frac13\), so the exponent in \cite{WY1} is optimal. There a cluster is large if it has at least \(n\) vertices, but the graph in the proof below can be adapted to this. It is enough to join \(n\) new vertices to \(a\) and \(n\) others to \(a'\) by edges that are always open, where \(n\) is larger than the number of all other vertices. For \(1<q<2\) we do not know the optimal exponent. For \(q=2\) no positive exponent is possible.

\begin{proof}
Take \(m\) disjoint copies of the tree of depth \(N\) in which every vertex has \(b\ge2\) children, and join their roots to one more vertex \(s\). Let all these edges have the weight \(w=q/(b-1)\). Let \(T\) be the set of all leaves, and add vertices \(a\), \(a'\) that are joined to all vertices of \(T\) by edges of weight \(W\). As in the proof of \eqref{eq:FW} let \(\nu\) be \(1\) at \(a\) and \(a'\) and \(0\) elsewhere, \(n=1\), \(A=\{a\}\), \(A'=\{a'\}\) and \(S=\{s\}\). As \(W\to\infty\), the probability of \(V_S\) converges to the probability of \(\{s\nconn T\}\) if \(T\) is identified to one vertex. The conditional probability of \(V_S\), given \(D(A,A')\), converges to the probability of \(\{s\nconn T\}\) if the clusters that meet \(T\) have the weight \(2\) instead of \(q\). We treat the two cases together. Let the clusters that meet \(T\) have the weight \(\alpha\), where \(\alpha=1\) or \(\alpha=2\). For \(\alpha=1\) this is the first case, up to a constant factor.

For the root of a tree of depth \(N\) let \(r_N\) be the total weight of the configurations in which the root is joined to \(T\), divided by the total weight of the others, where the weight of the cluster of the root is left out. If a vertex has a child \(u\) with the quotient \(r\), then the branch of \(u\) contributes \(q+\alpha r\) if the edge to \(u\) is closed and \(w(1+r)\) if it is open, where \(wr\) belongs to the case that \(u\) is joined to \(T\). So
\begin{equation}\label{eq:alpha}
 r_{N+1}=F_\alpha(r_N),\qquad F_\alpha(r)=\Bigl(1+\frac{wr}{q+w+\alpha r}\Bigr)^b-1 .
\end{equation}
Since \(w/(q+w)=\frac1b\), we have
\[
 F_\alpha(r)=r-a_\alpha r^2+O(r^3),\qquad a_\alpha=\Bigl(1-\frac1b\Bigr)\Bigl(\frac\alpha q-\frac12\Bigr).
\]
Moreover \(F_\alpha(r)<r\) for \(r>0\) and \(\alpha\ge\frac q2\). It is enough to show this for \(\alpha=\frac q2\). Put \(v=r/(2+r)\). Then \(1+r=\frac{1+v}{1-v}\) and \(1+F_{q/2}(r)=\bigl(\frac{1+v/b}{1-v/b}\bigr)^b\), and the claim follows from \(b\operatorname{artanh}(v/b)<\operatorname{artanh}(v)\). Since \(q\le2\), \(r_N\) decreases to \(0\) in both cases. We write \(x_N\) for \(r_N\) if \(\alpha=1\) and \(y_N\) if \(\alpha=2\). From \(1/r_{N+1}-1/r_N\to a_\alpha\) we get \(1/(Nx_N)\to a_1\) and \(1/(Ny_N)\to a_2>0\), and therefore
\[
 \frac{y_N}{x_N}\ \to\ \frac{a_1}{a_2}=\frac{2-q}{4-q}.
\]

In the same way, the probability of \(\{s\nconn T\}\) is \(q/(q+\alpha R)\) with \(1+R=\bigl(1+\frac{wr_N}{q+w+\alpha r_N}\bigr)^m\). So as \(m\to\infty\) with fixed \(N\), the quotient of the logarithm of the conditional probability of \(V_S\) and that of its probability converges to
\[
 \log\Bigl(1+\frac{wy_N}{q+w+2y_N}\Bigr)\Big/\log\Bigl(1+\frac{wx_N}{q+w+x_N}\Bigr),
\]
and as \(N\to\infty\) this converges to \(\frac{2-q}{4-q}\). If \(\epsilon\) is larger, we choose first \(N\), then \(m\) and then \(W\) large enough, and the conditional probability of \(V_S\) is larger than \(P(V_S)^\epsilon\).
\end{proof}

\section{Two large clusters}\label{se:two}

In this section \(\beta\) is part of the couplings, and we assume that \(\theta^0=0\), so that all clusters are finite \(\fr\)-almost surely. For finite \(H\subset V\) let \(E(H)\) be the set of the edges inside \(H\).

\begin{lemma}\label{le:markov}
Let \(\theta^0=0\). \textup{(i)} Let \(H\subset V\) be finite. Under \(\fr\), given the states of all edges that are not in \(E(H)\), the edges in \(E(H)\) have the law of the random-cluster measure on \(H\) in which those vertices of \(H\) are identified that are joined by open edges outside \(E(H)\). \textup{(ii)} The inequality \eqref{eq:S} holds for \(P=\fr\), finite \(A\), \(A'\), \(S\subset V\), and all \(\nu\) and \(n\).
\end{lemma}

\begin{proof}
(i) Let \(A\) be an event that depends on \(E(H)\), and let \(f(\omega)\) be its probability under the measure described in (i). Let \(f_R\) be defined in the same way, but with only those open edges outside \(E(H)\) that are inside \(\Lambda_R\). If \(f\ne f_R\), then \(H\conn V\setminus\Lambda_R\). Let \(B\) be an event that depends on finitely many edges outside \(E(H)\). For large \(M\) we have \(\fr_{\Lambda_M}(A\cap B)=\fr_{\Lambda_M}[\1_Bf]\), and this differs from \(\fr_{\Lambda_M}[\1_Bf_R]\) by at most \(\fr_{\Lambda_M}(H\conn V\setminus\Lambda_R)\le\fr(H\conn V\setminus\Lambda_R)\). Since \(f_R\) depends on finitely many edges, we can let \(M\to\infty\) and then \(R\to\infty\), and get \(\fr(A\cap B)=\fr[\1_Bf]\).

(ii) In \eqref{eq:M} the clusters that meet \(A\cup A'\cup S\) are finite. So for large \(M\) they are the same in \(\omega_M\) and in \(\omega\), and the indicators of the events in \eqref{eq:S} converge.
\end{proof}

Let \(V_0\subset V\), and \(\nu(K)=|K\cap V_0|\). So \(\nu_x=1\) for \(x\in V_0\) and \(\nu_x=0\) otherwise. Let \((H_i)_{i\in\cI}\) be a countable family of pairwise disjoint finite sets \(H_i\subset V_0\), called tiles, and let \(x_i,y_i\in H_i\) and an integer \(n\ge1\) be given. Let
\begin{align*}
 F_i&=\{x_i,y_i\text{ are joined by open edges in }E(H_i)\},\\
 D_i&=\{C_{x_i}\ne C_{y_i},\ \nu(C_{x_i})\ge n,\ \nu(C_{y_i})\ge n\},
\end{align*}
\(r_i=\fr(F_i\mid\text{edges not in }E(H_i))\), \(\rho_i=\fr_{H_i}(F_i)\), and
\[
 \xi_i=r_i-\1_{F_i},\qquad Y_i=\sum_{K:\,K\cap H_i\ne\emptyset}\min\{\nu(K)/n,1\},
\]
where the sum is over the clusters that meet \(H_i\).

\begin{lemma}\label{le:tiles}
Let \(\theta^0=0\). Then \(\E[\xi_iY_i]\ge\rho_i\fr(D_i)\) for all \(i\), and for every \(z\in V\)
\begin{equation}\label{eq:along}
 \E\left[\frac1{\max\{n,\nu(C_z)\}}\ \Bigl|\sum_{i:\,H_i\cap C_z\ne\emptyset}\xi_i\Bigr|\right]\ \le\ \frac3{\sqrt n}.
\end{equation}
\end{lemma}

The proof is that of \cite[Lemma~3.1]{WY2}. We give it because we need to see that it does not use translations, and that the tiles must be contained in \(V_0\).

\begin{proof}
By Lemma~\ref{le:markov}(i) and the comparison of boundary conditions, \(r_i\ge\rho_i\), and \(r_i\) is increasing in the edges outside \(E(H_i)\).

An open edge that is added in \(E(H_i)\) can only join two clusters that both meet \(H_i\). This does not increase \(Y_i\). If it destroys \(D_i\), then it joins two clusters with \(\nu\ge n\), and \(Y_i\) decreases by \(1\). So \(Y_i-\1_{D_i}\) is decreasing in the edges in \(E(H_i)\), and so is \(\xi_i\). Given the edges outside \(E(H_i)\), the mean of \(\xi_i\) is \(0\). By the FKG inequality for the conditional law, \(\E[\xi_i(Y_i-\1_{D_i})]\ge0\). Since \(F_i\cap D_i=\emptyset\), this gives \(\E[\xi_iY_i]\ge\E[\xi_i\1_{D_i}]=\E[r_i\1_{D_i}]\ge\rho_i\fr(D_i)\).

For the second part, order the tiles that meet \(C_z\) by the number of edges in a shortest open path from \(z\) to the tile, and tiles with the same number by a fixed order of \(\cI\). Let \(R_i\) be the position of tile \(i\), with \(R_i=\infty\) if it does not meet \(C_z\), and let \(S_m=\sum_{i:R_i\le m}\xi_i\). We claim that \(\E[S_m^2]\le m\). Since \(|\xi_i|\le1\), the diagonal terms contribute at most \(m\). Let \(i\ne j\). The event \(\{R_j<R_i\le m\}\) is determined by the edges outside \(E(H_i)\). Indeed, a path that uses an edge in \(E(H_i)\) has reached \(H_i\) before, so such edges have no influence on the distance from \(z\) to \(H_i\), nor on which tiles have at most this distance, nor on their distances. Given the edges outside \(E(H_i)\), \(\xi_i\) is decreasing in \(E(H_i)\) with mean \(0\), and \(\xi_j=r_j-\1_{F_j}\) is increasing in \(E(H_i)\), because \(F_j\) depends only on \(E(H_j)\), which is disjoint from \(E(H_i)\). By the FKG inequality \(\E[\xi_i\xi_j\1\{R_j<R_i\le m\}]\le0\). At most \(m^2\) terms are different from \(0\) in each configuration, so we can sum, and the claim follows.

Let \(M=\max\{n,\nu(C_z)\}\). Each tile that meets \(C_z\) contains a vertex of \(C_z\cap V_0\), and the tiles are disjoint. So at most \(\nu(C_z)\) tiles meet \(C_z\), and \(S_m=S_\infty\) for \(m\ge M\). Since \(\sum_{m\ge M}\frac1{m(m+1)}=\frac1M\), the left side of \eqref{eq:along} is at most
\[
 \E\sum_{m\ge M}\frac{|S_m|}{m(m+1)}\ \le\ \sum_{m\ge n}\frac{\sqrt m}{m(m+1)}\ \le\ \frac3{\sqrt n}.\qedhere
\]
\end{proof}

\section{The iteration over scales}\label{se:iter}

The following proposition is the argument of \cite[Section~4]{WY2} up to the passage to the critical point, in a general form. Let
\[
 \delta=5^{-1/t^2}.
\]

\begin{proposition}\label{pr:iter}
Let \(1\le q<2\) and \(\theta^0=0\). Let \(X\) be a metric space, with metric \(\mathrm d\), such that for all \(x,y\in X\) and \(j\ge1\) with \(\mathrm d(x,y)\le2^j\) there is \(z\in X\) with \(\mathrm d(x,z),\mathrm d(z,y)\le2^{j-1}\). For every \(x\in X\) let \(K_x\subset V_0\) be a finite set. Let \(\nu(K)=|K\cap V_0|\) and \(M_x=\max_{z\in K_x}\nu(C_z)\), and suppose that there are constants \(C\), \(\kappa\), \(c>0\) such that
\begin{enumerate}
\item[\textup{(a)}] the law of \(M_x\) under \(\fr\) does not depend on \(x\);
\item[\textup{(b)}] for all integers \(n\ge1\) and all \(x,y\) with \(\mathrm d(x,y)\le1\), the probability that two different clusters with \(\nu\ge n\) meet \(K_x\) and \(K_y\), respectively, is at most \(Cn^{-1/2}\);
\item[\textup{(c)}] every vertex is in at most \(\kappa\) of the sets \(K_x\);
\item[\textup{(d)}] for every \(j\ge1\) there is a finite \(Q_j\subset X\) of diameter at most \(2^j\) with \(|Q_j|\ge c8^j\).
\end{enumerate}
Then there is \(j_0\), which depends only on \(q\), \(C\), \(\kappa\) and \(c\), such that \(\fr(M_x\ge7^{j_0})<1-\delta/2\).
\end{proposition}

\begin{proof}
Let \(\pi_j=\fr(M_x\ge7^j)\). A cluster is called large if \(\nu\ge n=7^j\). Suppose that \(\pi_j\ge1-\delta\). For all \(z\in X\) we have \(\fr(V_{K_z})=1-\pi_j\le\delta\), so \(\fr(V_{K_z})^{t^2}\le\frac15\). By Lemma~\ref{le:markov}(ii), for all \(x,y,z\in X\) the probability of \(D(K_x,K_y)\cap V_{K_z}\) is at most \(\frac15\fr(D(K_x,K_y))\). If \(D(K_x,K_y)\) occurs and a large cluster meets \(K_z\), then it is different from one of the two clusters in the definition of \(D(K_x,K_y)\), so \(D(K_x,K_z)\) or \(D(K_z,K_y)\) occurs. Hence
\[
 \tfrac45\,\fr(D(K_x,K_y))\ \le\ \fr(D(K_x,K_z))+\fr(D(K_z,K_y)).
\]
We choose \(z\) between \(x\) and \(y\) and iterate \(j\) times. With (b) it follows that
\begin{equation}\label{eq:Dj}
 \fr(D(K_x,K_y))\ \le\ \bigl(\tfrac52\bigr)^jC\,7^{-j/2}\qquad\text{if }\mathrm d(x,y)\le2^j .
\end{equation}

Let \(N_j\) be the number of \(x\in Q_j\) with \(7^j\le M_x<7^{j+1}\). Then \(\E N_j=|Q_j|(\pi_j-\pi_{j+1})\). For each such \(x\) we choose a large cluster \(Z\) that meets \(K_x\). It has \(\nu(Z)<7^{j+1}\), so by (c) at most \(7^{j+1}\kappa\) of the sets \(K_y\) meet \(Z\). For all other \(y\in Q_j\) that are counted in \(N_j\) the event \(D(K_x,K_y)\) occurs. So by \eqref{eq:Dj}
\[
 (\E N_j)^2\ \le\ \E N_j^2\ \le\ 7^{j+1}\kappa|Q_j|+|Q_j|^2\bigl(\tfrac52\bigr)^jC\,7^{-j/2},
\]
and with (d)
\begin{equation}\label{eq:step}
 (\pi_j-\pi_{j+1})^2\ \le\ \frac{7\kappa}c\Bigl(\frac78\Bigr)^j+C\Bigl(\frac5{2\sqrt7}\Bigr)^j .
\end{equation}
Here \(\frac5{2\sqrt7}<1\). We choose \(j_0\ge1\) such that the sum over \(j\ge j_0\) of the square roots of the right side is less than \(\delta/2\). Since all clusters are finite, \(\pi_j\to0\). Let \(m\ge j_0\) be the smallest index with \(\pi_m<1-\delta\). Then \eqref{eq:step} holds for \(j_0\le j<m\), and \(\pi_{j_0}=\pi_m+\sum_{j=j_0}^{m-1}(\pi_j-\pi_{j+1})<1-\delta/2\).
\end{proof}

\section{Transitive graphs}

\begin{proof}[Proof of Theorem~\ref{th:trans}]
Let \(G_0\) be the graph on \(V\) formed by the given set of edges, \(\mathrm d\) its graph distance, \(B(x,r)\) its balls, and \(o\in V\) fixed. By transitivity \(\sum_yJ_{xy}\) does not depend on \(x\), so for small \(\beta\) the expected number of open edges at a vertex is less than \(1\) in the independent percolation that dominates \(\wi\), and \(\beta_c>0\). Let \(\frac12\beta_c\le\beta<\beta_c\). Then \(\theta^1(\beta)=\theta^0(\beta)=0\).

\emph{Step 1.} Let \(m\ge1\), and let \(D^*_n\) be the event that two different clusters with at least \(n\) vertices meet \(B(o,m)\). We show that
\begin{equation}\label{eq:ball}
 \fr_{\beta J}(D^*_n)\ \le\ C_m\,n^{-1/2},
\end{equation}
where \(C_m\) does not depend on \(n\) or on \(\beta\in[\frac12\beta_c,\beta_c)\). Let \(U_v\), \(v\in V\), be independent and uniformly distributed in \([0,1]\), and let \(\cN\) be the set of all \(v\) such that \(U_v>U_u\) for all \(u\in B(v,2m)\setminus\{v\}\). Two different elements of \(\cN\) have distance larger than \(2m\), so the balls \(H_i=B(i,m)\), \(i\in\cN\), are pairwise disjoint. The probability of \(o\in\cN\) is \(a=1/|B(o,2m)|\). For every \(i\in V\) let \((x_i,y_i)\) be uniformly distributed in \(H_i\times H_i\). All these random variables are independent, and independent of \(\omega\), which has the law \(\fr\). We write \(\E\) for the expectation on the common probability space. Given these random variables, we apply Lemma~\ref{le:tiles} with \(V_0=V\) and the tiles \(H_i\), \(i\in\cN\). The numbers \(\rho_i\) are bounded below by the minimum \(\rho>0\) over \(x,y\in B(o,m)\) of the probability of \(x\conn y\) under \(\fr_{B(o,m)}\) at \(\frac12\beta_c\). This is positive, because balls are connected in \(G_0\). If \(D_n^*\) occurs, then \(D_o\) has conditional probability at least \(|B(o,m)|^{-2}\). So the first part of the lemma gives
\[
 \E\bigl[\1\{o\in\cN\}\,\xi_oY_o\bigr]\ \ge\ \frac{a\rho}{|B(o,m)|^2}\,\fr(D^*_n).
\]
Since \(\min\{|K|/n,1\}=\sum_{z\in K}\frac1{\max\{n,|K|\}}\), we have
\[
 \E\bigl[\1\{o\in\cN\}\,\xi_oY_o\bigr]=\sum_{z\in V}\E\left[\frac{\1\{o\in\cN,\ C_z\cap H_o\ne\emptyset\}\,\xi_o}{\max\{n,|C_z|\}}\right].
\]
The terms are the values at \((o,z)\) of a function of two vertices that is invariant under \(\Gamma\). We apply the mass transport principle to the terms with the positive and with the negative part of \(\xi_o\). The sums are finite, because the sum over \(z\) of \(\1\{C_z\cap H_o\ne\emptyset\}/\max\{n,|C_z|\}\) is at most \(Y_o\le|H_o|\). It follows that the right side is
\[
 \E\left[\frac1{\max\{n,|C_o|\}}\sum_{i\in\cN:\,H_i\cap C_o\ne\emptyset}\xi_i\right]\ \le\ \frac3{\sqrt n},
\]
by the second part of the lemma. This proves \eqref{eq:ball} with \(C_m=3|B(o,m)|^2/(a\rho)\).

\emph{Step 2.} We apply Proposition~\ref{pr:iter} with \(X=V_0=V\), the metric \(\mathrm d\) and \(K_x=B(x,m)\). There are points in the middle, since \(\mathrm d\) is a graph distance. (a) holds by transitivity. If \(\mathrm d(x,y)\le1\), then \(K_x\cup K_y\subset B(x,m+1)\), and (b) holds with the constant \(C_{m+1}\) from \eqref{eq:ball}. (c) holds with \(\kappa=|B(o,m)|\), and (d) with \(Q_j=B(o,2^{j-1})\). So there is \(j_0=j_0(m)\) with
\begin{equation}\label{eq:below}
 \fr_{\beta J}\Bigl(\max_{z\in B(o,m)}|C_z|\ge7^{j_0}\Bigr)<1-\delta/2\qquad\text{for all }\beta\in[\tfrac12\beta_c,\beta_c).
\end{equation}

\emph{Step 3.} The event in \eqref{eq:below} is a finitely decided increasing event. By \eqref{eq:left} its probability at \(\beta_c\) is at most \(1-\delta/2\). So for every \(m\) the probability that \(B(o,m)\) meets an infinite cluster is at most \(1-\delta/2\) under \(\fr_{\beta_cJ}\). Since \(\delta\) does not depend on \(m\), we can let \(m\to\infty\), and the probability that there is an infinite cluster is at most \(1-\delta/2\). By Lemma~\ref{le:mix} it is \(0\) or \(1\). The condition of the lemma holds, because \(\Gamma\) acts by isometries of the infinite, locally finite graph \(G_0\) and is transitive. So \(\theta^0(\beta_c)=0\), and Corollary~\ref{co:comp} gives the rest.
\end{proof}

For \(V=\Z^d\) with translation-invariant couplings whose edges connect \(\Z^d\), finitely many vectors \(v\) with \(J_{0v}>0\) generate \(\Z^d\). They give a graph \(G_0\) as in the theorem if \(d\ge3\).

\section{Long-range models}\label{se:lr}

We prove Theorem~\ref{th:lr}. We use the maximum norm \(|x|\) on \(\Z^d\). There are \(\lambda>0\) and an integer \(k_0\ge1\) with \(J(x)\ge\lambda|x|^{-s}\) for \(|x|\ge k_0\).

First, \(0<\beta_c<\infty\), and the same holds for the critical point of the free measure. For small \(\beta\) the expected number of open edges at a vertex is less than \(1\) in the independent percolation that dominates \(\wi\). For the other bound we note that
\[
 1-\frac{p_e}{p_e+q(1-p_e)}=\frac q{e^{\beta J_e}-1+q}\ \le\ e^{-\beta J_e/q},
\]
because \(z^q-1\ge q(z-1)\) for \(z=e^{\beta J_e/q}\ge1\). So \(\fr\) dominates the independent percolation in which \(e\) is open with probability \(1-e^{-\beta J_e/q}\). On the sublattice \(k_0\Z^d\) all these probabilities are positive, and for large \(\beta\) there is an infinite cluster. For \(d\ge2\) it is enough to use the pairs of neighbours in \(k_0\Z^d\), and for \(d=1\) this is a theorem of Newman and Schulman \cite{NS}, in the form stated in \cite[Theorem~2.1]{Be}.

By Corollary~\ref{co:comp} the statement on \(q<2\) follows from that on the free measure. For the latter we follow Berger \cite{Be}, with a new argument for the following lemma.

\subsection{At most one large cluster in a cube}

An inhomogeneous random graph with total mass \(N\) and parameter \(\xi\) has finitely many vertices with masses \(m_i\in\{1,2,\dots\}\), \(\sum_im_i=N\), and independent edges, where \(i\) and \(j\) are joined with probability \(1-\exp(-m_im_jN^{-\xi})\). By a lemma of Berger \cite[Lemma~2.5]{Be}, which extends work of Aldous, for \(1<\xi<2\) and \(\gamma<1\) with \(18\gamma>16+\xi\) there are \(\varphi>0\) and \(N_0\) such that for \(N\ge N_0\) the probability that there are two components with mass at least \(N^\gamma\) is at most \(N^{-\varphi}\).

\begin{lemma}\label{le:merge}
Let \(q\ge1\) and \(1<\xi<2\). There are \(\gamma<1\), \(\varphi'>0\) and \(N_1\) such that the following holds. Let \(\Lambda\) be a finite set, and let \(S\subset\Lambda\) with \(|S|\ge N_1\). Consider the random-cluster measure \eqref{eq:rc} on \(\Lambda\) with weights \(w_e=e^{J_e}-1\), where \(J_e\ge|S|^{-\xi}\) for all pairs \(e\) in \(S\). Then the probability that there are two different clusters with at least \(|S|^\gamma\) vertices in \(S\) is at most \(q^2|S|^{-\varphi'}\).
\end{lemma}

\begin{proof}
Choose \(\xi_0\in(\xi,2)\), then \(\gamma<1\) with \(18\gamma>16+\xi_0\) and \(\gamma\xi_0\ge\xi\), and let \(\varphi\), \(N_0\) belong to \(\xi_0\) and \(\gamma\).

Given \(\omega\), we colour every cluster red with probability \(1/q\), independently. Let \(\mathcal R\) be the set of all vertices in red clusters. A red cluster has the weight \(q\cdot\frac1q=1\), and any other cluster the weight \(q-1\). No open edge joins \(\mathcal R\) to its complement. So the joint weight of \((\omega,\mathcal R)\) is
\[
 \prod_{e\in\omega}w_e\cdot(q-1)^{\#\{\text{clusters in }\Lambda\setminus\mathcal R\}},
\]
and given \(\mathcal R\) the edges inside \(\mathcal R\) are \emph{independent}, and \(e\) is open with probability \(w_e/(1+w_e)=1-e^{-J_e}\). The clusters inside \(\mathcal R\) are the clusters of this independent percolation.

If there are two different clusters with at least \(|S|^\gamma\) vertices in \(S\), then, given \(\omega\), two such clusters are both red with probability at least \(q^{-2}\). So it is enough to show that for every given \(\mathcal R\) the independent percolation inside \(\mathcal R\) has two such clusters with probability at most \(|S|^{-\varphi'}\). Let \(N=|S\cap\mathcal R|\). If \(N<|S|^\gamma\), then there is no such cluster. Otherwise \(N^{-\xi_0}\le|S|^{-\gamma\xi_0}\le|S|^{-\xi}\le J_e\) for all pairs \(e\) in \(S\cap\mathcal R\). So the percolation inside \(\mathcal R\) is the union of two independent percolations \(\omega'\) and \(\omega''\), where in \(\omega''\) every pair in \(S\cap\mathcal R\) is open with probability \(1-\exp(-N^{-\xi_0})\), and no other. Given \(\omega'\), we consider the clusters of \(\omega'\) inside \(\mathcal R\) that meet \(S\) as vertices of a graph, with the number of their vertices in \(S\) as the mass, and join two of them if they are joined by an edge of \(\omega''\). This is an inhomogeneous random graph with total mass \(N\) and parameter \(\xi_0\), and its components correspond to the clusters that meet \(S\). So the probability of two clusters with at least \(|S|^\gamma\ge N^\gamma\) vertices in \(S\) is at most \(N^{-\varphi}\le|S|^{-\gamma\varphi}\), if \(|S|^\gamma\ge N_0\).
\end{proof}

For \(q=1\) the colouring is not needed, and this is Berger's argument. In general the proof in \cite{Be} splits the configuration \(\omega\) itself into two independent parts, one of which is an independent percolation in which \(e\) is open with a small probability \(\varepsilon_e\). Let \(\eta_e=\varepsilon_e/(1-\varepsilon_e)\). By inclusion and exclusion such a decomposition exists if and only if
\[
 Z(B)=\sum_{A\subset B}q^{k(A)}\prod_{e\in A}w_e\prod_{e\in B\setminus A}(-\eta_e)\ \ge\ 0\qquad\text{for all sets }B\text{ of edges,}
\]
because \(Z(B)\) is, up to a positive factor, the probability that \(B\) is the set of the open edges of the other part, and conversely these numbers define a law for the other part if none of them is negative. If \(q\) is an integer, then \(q^{k(A)}\) is the number of colourings of the vertices with \(q\) colours that are constant on the clusters of \(A\). So \(Z(B)\) is the sum over all colourings of the product over \(e\in B\) of \(w_e\1\{\text{equal colours}\}-\eta_e\). As functions of the difference of the colours in \(\Z/q\Z\) these factors have the Fourier coefficients \((w_e-q\eta_e)/q\) and \(w_e/q\), and it follows that \(Z(B)\ge0\) if \(q\eta_e\le w_e\) for all \(e\). So for integers \(q\), which may be the case that is meant in \cite{Be}, the argument there can be used. For \(1<q<2\) it can fail, however small \(\eta_e\) is. Let the graph consist of three paths of length \(\ell\) between two vertices that have no other vertices in common, let \(B\) be the set of all its edges, and let \(w_e=w\) and \(\eta_e=\eta\) with \(0<q\eta<w\). Then
\[
 Z(B)=\frac{w^{3\ell}}q\bigl(a^3+3(q-1)a+(q-1)(q-2)\bigr),\qquad a=\Bigl(1-\frac{q\eta}w\Bigr)^\ell .
\]
It is enough to check this for all integers \(q\ge1\), where we do not need \(q\eta<w\), since both sides are polynomials in \(q\). (The bracket is \(0\) for \(q=0\).) In this case the product over the edges of one path, summed over the colours of its inner vertices, is \(w^\ell\bigl(\1\{\text{equal colours}\}+\frac{a-1}q\bigr)\) as a function of the colours of the two ends, and it remains to sum its third power. For \(1<q<2\) and large \(\ell\) the number \(Z(B)\) is negative.

\subsection{Large clusters in finite cubes}

Let \(q\ge1\) and let \(\beta>0\) with \(\theta^0(\beta)>0\).

\begin{lemma}\label{le:cube}
For all \(\varepsilon>0\) and \(\rho>0\) there are arbitrarily large \(N\) such that under the free measure on \(\Lambda=\{0,\dots,N-1\}^d\) there is a cluster with at least \(\rho N^{s/2}\) vertices with probability at least \(1-\varepsilon\).
\end{lemma}

\begin{proof}
Let \(L=k_0\Z^d\). We count only vertices in \(L\), because all pairs in \(L\) have positive couplings. Let \(\alpha=\theta^0(\beta)\). Choose \(\xi\) with \(\max(1,s/d)<\xi<2\), and \(\gamma\), \(\varphi'\) as in Lemma~\ref{le:merge}. Let \(\eta>0\) with \((1+\eta)\gamma<1\), and let \(\varepsilon'=\varepsilon/16\).

\emph{First scale.} For a multiple \(\ell_0\) of \(k_0\) and the cube \(Q=\{0,\dots,\ell_0-1\}^d\) consider the event that at least \(\frac\alpha2|Q\cap L|\) vertices of \(Q\cap L\) are in infinite clusters. By Lemma~\ref{le:mix}, applied to the group of the translations by vectors in \(L\), and the ergodic theorem its probability under \(\fr\) is at least \(1-\varepsilon'\) if \(\ell_0\) is large. The infinite cluster is unique \cite{GKN}. So there is \(k_1=k_1(\ell_0)\) such that with probability at least \(1-2\varepsilon'\) there are at least \(\frac\alpha2|Q\cap L|\) vertices in \(Q\cap L\) that are joined to each other by open edges inside \(Q^+=\{-k_1,\dots,\ell_0+k_1-1\}^d\). This is an increasing event that depends on finitely many edges. So its probability is at least \(1-3\varepsilon'\) also under \(\fr_{Q^{++}}\), where \(Q^{++}=\{-k_2,\dots,\ell_0+k_2-1\}^d\) with some \(k_2\ge k_1\), and then under \(\fr_\Lambda\) for every finite \(\Lambda\supset Q^{++}\). The same holds for all translates by vectors in \(L\).

\emph{The other scales.} Let \(\ell_i=\ell_{i-1}\lfloor\ell_{i-1}^\eta\rfloor\) for \(i\ge1\), and \(\delta_i=\frac\alpha2\prod_{j=1}^i2^{-j}\). If \(\ell_0\) is large, then \(\ell_i\ge\ell_{i-1}^{1+\eta/2}\), so that \(\ell_i\) increases at least doubly exponentially, and for all \(i\ge1\) we have \((\ell_i/k_0)^d\ge N_1\) with \(N_1\) from Lemma~\ref{le:merge}, and
\begin{equation}\label{eq:cond}
 \delta_{i-1}(\ell_{i-1}/k_0)^d\ \ge\ (\ell_i/k_0)^{d\gamma},\qquad \beta\lambda\ell_i^{-s}\ \ge\ (\ell_i/k_0)^{-d\xi}.
\end{equation}
The first inequality holds for large \(\ell_0\) because \(\ell_i\le\ell_{i-1}^{1+\eta}\), \((1+\eta)\gamma<1\) and \(\delta_{i-1}\ge\frac\alpha22^{-i^2}\), and the second because \(s<d\xi\). None of these conditions on \(\ell_0\) involves \(k_1\) or \(k_2\). We fix \(\ell_0\), and with it \(k_1\) and \(k_2\). Let \(n\) be so large that \(\ell_n\ge k_2\), and
\[
 \Lambda=\{-k_2,\dots,\ell_n+k_2-1\}^d .
\]
The cube \(\{0,\dots,\ell_n-1\}^d\) is divided into cubes of side \(\ell_{n-1}\), called cubes of level \(n-1\), these into cubes of level \(n-2\), and so on. A cube \(Q\) of level \(i\) is called alive if there is a cluster of the configuration in \(\Lambda\) that has at least \(\delta_i|Q\cap L|\) vertices in \(Q\cap L\). Let \(\pi_i\) be the maximum over the cubes of level \(i\) of the probability under \(\fr_\Lambda\) that the cube is not alive. By the first scale \(\pi_0\le3\varepsilon'\).

Let \(Q\) be a cube of level \(i\ge1\). Suppose that at least a proportion \(2^{-i}\) of the cubes of level \(i-1\) in \(Q\) are alive, and that there are no two different clusters with at least \(|Q\cap L|^\gamma\) vertices in \(Q\cap L\). By the first part of \eqref{eq:cond} the clusters that make the smaller cubes alive have at least \(|Q\cap L|^\gamma\) vertices in \(Q\cap L\). So they are the same cluster. It has at least \(2^{-i}\delta_{i-1}|Q\cap L|=\delta_i|Q\cap L|\) vertices in \(Q\cap L\), and \(Q\) is alive. By Markov's inequality the probability that more than a proportion \(1-2^{-i}\) of the smaller cubes is not alive is at most \(\pi_{i-1}/(1-2^{-i})\). By the second part of \eqref{eq:cond}, Lemma~\ref{le:merge} applies to \(S=Q\cap L\), as \(|x-y|\le\ell_i\) for \(x,y\in Q\). Hence
\[
 \pi_i\ \le\ \frac{\pi_{i-1}}{1-2^{-i}}+q^2(\ell_i/k_0)^{-d\varphi'} .
\]
Since \(\prod_{i\ge1}(1-2^{-i})^{-1}<4\), we get \(\pi_n\le4\bigl(3\varepsilon'+q^2\sum_{i\ge1}(\ell_i/k_0)^{-d\varphi'}\bigr)\le16\varepsilon'=\varepsilon\), if \(\ell_0\) was chosen large enough. So with probability at least \(1-\varepsilon\) there is a cluster in \(\Lambda\) with at least \(\delta_n(\ell_n/k_0)^d\) vertices. The side of \(\Lambda\) is \(N=\ell_n+2k_2\le3\ell_n\). Since \(\ell_n\) increases at least doubly exponentially in \(n\), while \(\delta_n\ge\frac\alpha22^{-n^2}\) for \(n\geq 1\), and \(s/2<d\), this number is larger than \(\rho N^{s/2}\) if \(n\) is large.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of Theorem~\ref{th:lr}]
We show that \(\theta^0(\beta)>0\) implies \(\theta^0(\beta')>0\) for some \(\beta'<\beta\). This proves the statement on the free measure, because its critical point is positive and finite. Consider the following site-bond percolation on \(\Z^d\): each \(u\in\Z^d\) is alive with probability \(1-2\varepsilon\), each pair \(uv\) is open with probability \(1-\exp(-\kappa|u-v|^{-s})\), all independently. If \(\varepsilon\) is small and \(\kappa\) is large, then there is an infinite cluster of alive vertices. For \(d\ge2\) this is clear, since nearest-neighbour site-bond percolation with parameters close to \(1\) has an infinite cluster. For \(d=1\) and \(1<s<2\) it is again the theorem of Newman and Schulman. We fix such \(\varepsilon\) and \(\kappa\).

Let \(\rho=\bigl(2^{s+3}q\kappa/(\beta\lambda)\bigr)^{1/2}\), and choose \(N\) as in Lemma~\ref{le:cube} for \(\varepsilon\) and \(\rho\), and so large that the two inequalities below hold in which we say that \(N\) is large. For \(u\in\Z^d\) let \(B_u=Nu+\{0,\dots,N-1\}^d\), and call \(u\) alive if there is a set of at least \(\rho N^{s/2}\) vertices of \(B_u\) that are joined to each other by open edges inside \(B_u\). The probability of this under \(\fr_{B_u,\beta'J}\) is continuous in \(\beta'\). So we can choose \(\beta'\in[\frac12\beta,\beta)\) such that it is at least \(1-2\varepsilon\). Under \(\fr_{\beta'J}\), given the edges that are not inside \(B_u\), the law of the edges inside \(B_u\) dominates \(\fr_{B_u,\beta'J}\). So the set of the alive \(u\) dominates a set in which all \(u\) are contained independently with probability \(1-2\varepsilon\).

For alive \(u\) let \(Z_u\subset B_u\) be a set of \(m=\lceil\rho N^{s/2}\rceil\) vertices that are joined inside \(B_u\), chosen by a fixed rule. Let \(u\ne v\) be alive. At most \(m(2k_0)^d\) of the pairs \((x,y)\in Z_u\times Z_v\) have \(|x-y|<k_0\), and this is at most \(\frac12m^2\) if \(N\) is large. For the others \(k_0\le|x-y|\le2N|u-v|\). Given all edges inside the cubes, and given the states of all other edges between different cubes, an edge \(e\) between \(B_u\) and \(B_v\) is open with probability at least \(p_e/q\) by \eqref{eq:energy}, where \(p_e=1-e^{-\beta'J_e}\). For large \(N\) and all \(u\ne v\) we have \(p_e\ge1-\exp(-\frac12\beta\lambda(2N|u-v|)^{-s})\ge\frac14\beta\lambda(2N|u-v|)^{-s}\). So the probability that no edge between \(Z_u\) and \(Z_v\) is open is at most
\[
 \exp\Bigl(-\frac{m^2}2\cdot\frac{\beta\lambda}{4q}\,(2N|u-v|)^{-s}\Bigr)\ \le\ \exp\Bigl(-\frac{\beta\lambda\rho^2}{2^{s+3}q}\,|u-v|^{-s}\Bigr)=\exp(-\kappa|u-v|^{-s}).
\]
This bound holds for each pair \(uv\) whatever the other edges are. Therefore the pairs of alive vertices that are joined in this way dominate the site-bond percolation above. So there is an infinite cluster under \(\fr_{\beta'J}\) with positive probability.
\end{proof}

\section{Three or more translation directions}

\subsection{Clusters in a strip}

\begin{proof}[Proof of Theorem~\ref{th:strip}]
We include \(\beta\) in the couplings, so that \(\beta=1\). Let \(F\subset I\) be finite. We first enlarge \(F\) so that \(V_0=\Z^k\times F\) is connected by the edges inside \(V_0\) with \(J_e>0\). Fix \(h_0\in F\). Join \((0,h_0)\) by finite paths to \((e_i,h_0)\), \(i\le k\), where \(e_i\) are the unit vectors, and to \((0,h)\), \(h\in F\). Let \(F'\supset F\) be the set of all heights on these paths. Let \(y\in\Z^k\) and \(h\in F'\). Some \((x,h)\) is on one of the paths. The translate of this path by \(y-x\) joins \((y,h)\) to \((y-x,h_0)\) in \(\Z^k\times F'\), and all \((z,h_0)\) are joined to each other by translates of the first \(k\) paths. So \(\Z^k\times F'\) is connected, and we replace \(F\) by \(F'\).

Let \(\nu(K)=|K\cap V_0|\), and for \(m\ge1\) and \(x\in\Z^k\) let \(K_x=(x+\{-m,\dots,m\}^k)\times F\). Choose \(l>m\) such that any two vertices of \(\{-m-1,\dots,m+1\}^k\times F\) are joined inside \(H=\{-l,\dots,l\}^k\times F\) by edges with \(J_e>0\). We use finitely many edges for this, and \(J^{(n)}_e\ge\frac12J_e\) for all of them if \(n\ge n_0\). So for \(n\ge n_0\) the probability under the free measure on \(H\) with couplings \(J^{(n)}\) that two given such vertices are joined is at least some \(\rho>0\), which does not depend on \(n\). The number \(n_0\) can depend on \(m\).

\emph{Step 1.} Let \(n\ge n_0\). Since \(\wi_{J^{(n)}}\) has no infinite cluster, \(\theta^0=0\) for \(J^{(n)}\). (The couplings \(J^{(n)}\) need not connect \(V\), but this was used only in the definition of \(\theta^i=0\).) The sets \(H_i=H+((2l+1)i,0)\), \(i\in\Z^k\), are pairwise disjoint, and their union is \(V_0\). Let \(x_0,y_0\in\{-m-1,\dots,m+1\}^k\times F\) and let \(x_i,y_i\) be their translates in \(H_i\). Let \(n'\ge1\) be the threshold for large clusters, which is called \(n\) in Section~\ref{se:two}. By the first part of Lemma~\ref{le:tiles} \(\rho\,\fr(D_0)\le\E[\xi_0Y_0]\), and
\[
 \E[\xi_0Y_0]=\sum_{i\in\Z^k}\sum_{z\in H_i}\E\left[\frac{\xi_0\1\{C_z\cap H_0\ne\emptyset\}}{\max\{n',\nu(C_z)\}}\right]=\sum_{z\in H_0}\E\left[\frac{\sum_{i:\,H_i\cap C_z\ne\emptyset}\xi_i}{\max\{n',\nu(C_z)\}}\right]\le\frac{3|H|}{\sqrt{n'}} .
\]
In the second step the term with index \(i\) is translated by \(-(2l+1)i\). The sums converge absolutely, because \(|\xi_i|\le1\) and at most \(\nu(C_z)\) tiles meet \(C_z\). Summing over \(x_0\) and \(y_0\) we see that condition (b) of Proposition~\ref{pr:iter} holds for \(\fr_{J^{(n)}}\), the sets \(K_x\) and the maximum norm on \(X=\Z^k\), with a constant that does not depend on \(n\ge n_0\).

\emph{Step 2.} The other conditions of Proposition~\ref{pr:iter} are clear, with \(\kappa=(2m+1)^k\) and \(Q_j=\{0,\dots,2^j-1\}^k\), which has \(2^{jk}\ge8^j\) elements. In the middle between \(x\) and \(y\) there is a point of \(\Z^k\) as required, by rounding each coordinate. So there is \(j_0(m)\) such that for all \(n\ge n_0(m)\) the probability of \(\max_{z\in K_0}\nu(C_z)\ge7^{j_0(m)}\) under \(\fr_{J^{(n)}}\) is less than \(1-\delta/2\). By \eqref{eq:left} it is at most \(1-\delta/2\) under \(\fr_J\).

\emph{Step 3.} So for every \(m\) the probability under \(\fr_J\) that a cluster with \(\nu=\infty\) meets \(K_0\) is at most \(1-\delta/2\). We let \(m\to\infty\). The event that there is a cluster with infinitely many vertices in \(V_0\) is invariant under \(\Z^k\), and by Lemma~\ref{le:mix} its probability is \(0\).
\end{proof}

\subsection{Layers}

\begin{proof}[Proof of Theorem~\ref{th:layer}]
We use the following theorem \cite[Theorem~8]{Pe}. Consider a bond percolation process on \(\Z^k\times I\) with edges as in (a) and (b), whose law is invariant under \(\Z^k\) and for which every vertex has finitely many open edges almost surely. For finite \(S\subset\Z^k\times I\) let \(p_S\) be the conditional probability, given the other edges, that all edges inside \(S\) of the two kinds in (a) are open. Suppose that \(p_S>0\) almost surely for all \(S\), and that for every \(n\) and every \(\varepsilon>0\) there is \(\delta'>0\) such that \(p_S<\delta'\) has probability at most \(\varepsilon\) for all \(S=\{0,\dots,n-1\}^k\times\{h\}\) with \(h\in I_1\cup I_2\cup\cdots\), where the sets \(I_j\) are as in (c). Then there is at most one infinite cluster almost surely.

The measure \(\fr_{\beta_cJ}\) satisfies these conditions by \eqref{eq:energy} and (c). Suppose that there is an infinite cluster with positive probability under \(\fr_{\beta_cJ}\). By Lemma~\ref{le:mix} there is one almost surely, and it is unique. We call it \(Z\). There is a height \(h\) such that \((0,h)\in Z\) with positive probability. The random set \(\{x\in\Z^k:(x,h)\in Z\}\) has a law that is invariant under translations. By the ergodic theorem it is infinite with positive probability. This contradicts Theorem~\ref{th:strip} with \(\beta=\beta_c\), \(J^{(n)}=(1-\frac1{n+1})J\) and the strip \(\Z^k\times\{h\}\). So \(\theta^0(\beta_c)=0\), and Corollary~\ref{co:comp} gives the rest.
\end{proof}

\subsection{A strip of defects}

\begin{proof}[Proof of Theorem~\ref{th:defect}]
We include \(\beta\) in the couplings. Let \(V_0=\Z^k\times F\). By Corollary~\ref{co:comp} it is enough to show that \(\fr_{J'}\) has no infinite cluster. Suppose that it has one with positive probability. By Theorem~\ref{th:strip} almost surely all infinite clusters have only finitely many vertices in \(V_0\). So there are a finite set \(E_1\) of edges and an event of positive probability, on which there is an infinite cluster \(Z\) such that all open edges with an end in \(Z\cap V_0\) are in \(E_1\). By \eqref{eq:energy}, given all other edges, the edges in \(E_1\) are all closed with positive probability. If we close them, then the rest of \(Z\) outside \(V_0\) splits into finitely many clusters, because all degrees are finite. One of them is infinite, and it does not meet \(V_0\). So there is \(x\in V\) with
\begin{equation}\label{eq:avoid}
 \fr_{J'}\bigl(|C_x|=\infty,\ C_x\cap V_0=\emptyset\bigr)>0 .
\end{equation}

Let \(\Lambda=\Lambda_M\), and let \(C\subset\Lambda\) with \(x\in C\) and \(C\cap V_0=\emptyset\). Let \(Z_{J'}(\cdot)\) be the sum of the weights \eqref{eq:rc} for the graph with the given vertex set and couplings \(J'\). Then
\[
 \fr_{\Lambda,J'}(C_x=C)=u(C)\,\frac{Z_{J'}(\Lambda\setminus C)}{Z_{J'}(\Lambda)},
\]
where \(u(C)\) depends only on edges inside \(C\), and so it is the same for \(J\) and \(J'\). Let \(e\) be an edge inside \(\Lambda\cap V_0\). If \(w_e>0\), then the derivative of the logarithm of the quotient with respect to \(\log w_e\) is \(\fr_{\Lambda\setminus C}(e\text{ open})-\fr_\Lambda(e\text{ open})\le0\), and the quotient is continuous at \(w_e=0\). So it does not increase if \(J\) is replaced by \(J'\), and \(\fr_{\Lambda,J'}(C_x=C)\le\fr_{\Lambda,J}(C_x=C)\). We sum over all such \(C\) that are not contained in \(\Lambda_R\), and get
\[
 \fr_{\Lambda_M,J'}\bigl(C_x\cap V_0=\emptyset,\ C_x\not\subset\Lambda_R\bigr)\ \le\ \fr_{\Lambda_M,J}(x\conn V\setminus\Lambda_R)\ \le\ \fr_J(x\conn V\setminus\Lambda_R).
\]
Now consider \eqref{eq:M} for \(J'\). If \(C_x(\omega)\) is infinite and does not meet \(V_0\), then \(C_x(\omega_M)\) does not meet \(V_0\), and it is not contained in \(\Lambda_R\) if \(M\) is large. So the probability in \eqref{eq:avoid} is at most \(\fr_J(x\conn V\setminus\Lambda_R)\) for every \(R\). By \eqref{eq:inf} this tends to \(0\), since \(\fr_J\) has no infinite cluster. This is a contradiction.
\end{proof}

In the example after Theorem~\ref{th:defect} take \(J^{(n)}\) with \(K_n\) increasing to \(K_c(\beta)\), if \(K_c(\beta)>1\). If \(K_c(\beta)=1\), then there is nothing to prove, because \(\beta\) is smaller than the critical value for \(K=1\).

\subsection{The example}

\begin{proof}[Proof of Proposition~\ref{pr:ex}]
All couplings are positive, and every vertex has at most \(2k+2\) edges.

Let \(\beta<1\). By \eqref{eq:energy} \(\wi\) is dominated by independent percolation with parameters \(p_e=1-e^{-\beta J_e}\), and we show that this has no infinite cluster. The edge \(\{(x,h),(x,h+1)\}\) is closed with probability \(h^{-\beta}(\log h)^{-2\beta}\). The sum over \(h\) is infinite, so in every column \(\{x\}\times\{3,4,\dots\}\) the open vertical edges form only finite segments. The expected number of open horizontal edges with an end in a given column is at most \(\eta=2k\varepsilon\sum_{h\ge3}4^{-h}=\frac{k\varepsilon}{24}<1\). For \(n\ge1\) consider the sequences of \(n\) different open horizontal edges in which the first edge has an end in a given column, and every other edge has an end in the column to which the edge before it leads. Their expected number is at most \(\eta^n\), so almost surely there are only finitely many such sequences for all \(n\) together. A cluster that contains a vertex of the given column consists of vertical segments, and every segment except the first one is reached by such a sequence. So the cluster consists of finitely many finite segments.

Let \(\beta=1\). By \eqref{eq:energy} under \(\fr\) every vertical edge \(e=\{(x,h),(x,h+1)\}\) is closed, given all other edges, with a conditional probability of at most
\[
 \frac{q(1-p_e)}{p_e+q(1-p_e)}\ \le\ \min\Bigl\{\frac q{h(\log h)^2},\ c'\Bigr\},
\]
with some \(c'<1\), because \(p_e+q(1-p_e)\ge1\) and \(p_e\) is bounded away from \(0\). The sum over \(h\) of the right side is finite. So all edges of a column are open with positive probability, and there is an infinite cluster under \(\fr\) and under \(\wi\).
\end{proof}

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, carry out separate informal checks of the arguments and of the inequality of \cite{WY2}, and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}